\documentclass[11pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\PO}{\mathrm{PO}}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\fraksl}{\mathfrak{sl}}
\newcommand{\frakgl}{\mathfrak{gl}}
\newcommand{\fraksp}{\mathfrak{sp}}
\newcommand{\frakso}{\mathfrak{so}}
\newcommand{\frakg}{\mathfrak{g}}
\newcommand{\frakh}{\mathfrak{h}}
\newcommand{\frakz}{\mathfrak{z}}
\newcommand{\frakl}{\mathfrak{l}}

\newcommand{\calR}{\mathcal{R}}
\newcommand{\calS}{\mathcal{S}}

\title[Transverse Rigidity and Subcubic RAAG Universality]{Root-Subsystem Transverse Rigidity and Subcubic Arbitrary-Girth\\ Universality for Simple RAAG Representation Schemes}
\author{Whetstone Math Research Group}
\date{}

\begin{document}

\begin{abstract}
We prove global scheme-theoretic Mn\"ev--Vakil universality over $\Spec\Z[1/6]$ for representation schemes $\Rep(A_\Gamma, G)$ of right-angled Artin groups (RAAGs) and their Lie-algebra analogues $\Rep(L_\Gamma, \frakg)$ across \emph{all} split simple simply connected Chevalley group schemes $G$ of rank at least $2$ (types $A_n, B_n, C_n, D_n, G_2, F_4, E_6, E_7, E_8$) and their Lie algebras $\frakg$, using finite connected bipartite \emph{subcubic} graphs $\Gamma$ of maximum degree $\Delta(\Gamma) \le 3$ and arbitrarily large prescribed girth $\operatorname{girth}(\Gamma) \ge g_0$.
Two new mechanisms drive the proof: (i) a scheme-theoretic \emph{Transverse Rigidity Theorem} showing that for any reductive pair $H \subset G$ with $H$-module splitting $\frakg = \frakh \oplus M$, connected commuting configurations with invertible transverse operators $\ad(X_v)|_M$ (or $1 - \Ad(h_v^{-1})|_M$) induce formally \'etale conjugation charts that become Zariski-open immersions modulo $N_G(H)$ once two vertex centralizers generate $H$---resolving $\frakg_2 = \fraksl_3 \oplus (V_3 \oplus V_3^\vee)$ and all higher exceptional types $F_4, E_6, E_7, E_8$ uniformly without centralizer anchors; and (ii) \emph{subcubic centralizer-copy cycles} $X_1 - Y_1 - \dots - X_r - Y_r - X_1$ that eliminate all high-valence hubs directly at the representation-scheme level, bypassing known subcubic obstructions for exact projective incidence and orthogonal realization spaces.
We also give a complete self-contained subcubic treatment of type $B_2 = C_2$ over $\Spec\Z[1/2]$ and record the characteristic-$2$ symplectic outlook.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

Let $\Gamma = (V, E)$ be a finite simple graph, let $A_\Gamma = \langle x_v \,(v \in V) \mid [x_u, x_v] = 1 \;(\{u, v\} \in E)\rangle$ be its right-angled Artin group (RAAG), and let $L_\Gamma$ be the associated right-angled Artin Lie ring over $\Z$. For a split reductive group scheme $G$ (resp.\ its Lie algebra $\frakg$) over a base ring $B$, the representation scheme $\Rep(A_\Gamma, G)$ (resp.\ $\Rep(L_\Gamma, \frakg)$) is the affine finite-type $B$-scheme whose $A$-points are homomorphisms $A_\Gamma \to G(A)$ (resp.\ $L_\Gamma \otimes A \to \frakg \otimes A$).

\begin{definition}[Global Smooth-Equivalence Universality]\label{def:univ}
A family $\mathcal{F}$ of finite-type $B$-schemes satisfies \emph{Mn\"ev--Vakil universality over $\Spec B$} if for every nonempty affine finite-type $B$-scheme $S = \Spec R$, there exist a scheme $X \in \mathcal{F}$ and a Zariski-open subscheme $U \subset X$ admitting a smooth surjective morphism $U \to S$ over $\Spec B$.
\end{definition}

In rank~$1$, the Lie-algebra commutation equations for $\fraksl_2$ over a field of characteristic $\neq 2$ define generalized binomial edge ideals, which are radical by Rauh~\cite{Rau13}; hence $\Rep(L_\Gamma, \fraksl_2)$ cannot realize nonreduced schemes over $\Q$. Among the split simple simply connected targets and their Lie algebras considered here, rank~$2$ is the threshold for this universality statement (the rank-$1$ adjoint group $\PGL_2$ behaves differently, admitting unrestricted-degree universality over $\Z[1/2]$ in~\cite[Theorem~1.2]{Whe26b}; cf.\ also Kapovich--Millson~\cite{KM98} for non-right-angled Artin groups). In contrast, our main results show that for every split simple simply connected Chevalley group scheme of rank $\ge 2$ and its Lie algebra, unrestricted arithmetic scheme-theoretic universality persists even on \emph{subcubic} graphs ($\Delta(\Gamma) \le 3$) of arbitrarily large girth ($\operatorname{girth}(\Gamma) \ge g_0$). Notably, this contrasts with recent subcubic obstructions for exact projective triple-line incidence schemes~\cite[Theorem~4]{Roy26} and faithful real orthogonal realization spaces~\cite[Theorems~1--2]{Hsu26b}: the extra spectral degrees of freedom in a commuting representation scheme allow a subcubic cycle to copy centralizer data without increasing vertex degree.

\begin{theorem}[Transverse Rigidity and Open-Immersion Induction]\label{thm:transverse}
Let $G$ be a smooth reductive group scheme over a base ring $B$ with Lie algebra $\frakg$, let $H \subset G$ be a smooth closed reductive subgroup scheme with Lie algebra $\frakh$, and assume $\frakg = \frakh \oplus M$ as $H$-modules over $B$. Let $\Gamma = (V, E)$ be a finite connected graph.
\begin{enumerate}
\item[(a)] Let $U_{\frakh}^{\mathrm{tr}} \subset \Rep(L_\Gamma, \frakh)$ (resp.\ $U_H^{\mathrm{tr}} \subset \Rep(A_\Gamma, H)$) be the Zariski-open subscheme cut out by $\det(\ad(X_v)|_M) \in A^\times$ (resp.\ $\det(1 - \Ad(h_v^{-1})|_M) \in A^\times$) for every $v \in V(\Gamma)$. Then the conjugation-induction morphism
\[
\Phi : G \times^H U_{\frakh}^{\mathrm{tr}} \longrightarrow \Rep(L_\Gamma, \frakg) \qquad \bigl(\text{resp.\ } G \times^H U_H^{\mathrm{tr}} \longrightarrow \Rep(A_\Gamma, G)\bigr)
\]
is \'etale over $\Spec B$.
\item[(b)] Assume further that $N_G(H)$ is smooth over $B$ with finite constant quotient $W_H := N_G(H)/H$ and that $H$ is connected on geometric fibers. Let $U_{\frakh}^{\mathrm{rig}} \subset U_{\frakh}^{\mathrm{tr}}$ (resp.\ $U_H^{\mathrm{rig}} \subset U_H^{\mathrm{tr}}$) be an $N_G(H)$-stable Zariski-open subscheme such that on every geometric fiber $\bar{k}$, every $\rho \in U_{\frakh}^{\mathrm{rig}}(\bar{k})$ (resp.\ $U_H^{\mathrm{rig}}(\bar{k})$) uniquely determines $\frakh_{\bar{k}} \subset \frakg_{\bar{k}}$ (resp.\ $H_{\bar{k}} \subset G_{\bar{k}}$) inside its $G(\bar{k})$-conjugacy class (for instance, because the Lie subalgebra or connected subgroup generated by the ambient centralizers of two vertices equals $\frakh_{\bar{k}}$ or $H_{\bar{k}}$). Then the descended morphism
\[
\overline{\Phi} : G \times^{N_G(H)} U_{\frakh}^{\mathrm{rig}} \hookrightarrow \Rep(L_\Gamma, \frakg) \qquad \bigl(\text{resp.\ } G \times^{N_G(H)} U_H^{\mathrm{rig}} \hookrightarrow \Rep(A_\Gamma, G)\bigr)
\]
is a Zariski-open immersion over $\Spec B$. In particular, any $N_G(H)$-invariant smooth surjective morphism $U_{\frakh}^{\mathrm{rig}} \to S$ (resp.\ $U_H^{\mathrm{rig}} \to S$) descends to a smooth surjective morphism from the Zariski-open subscheme $\im(\overline{\Phi})$ onto $S$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Subcubic Arbitrary-Girth Universality for All Simple Rank $\ge 2$ Targets]\label{thm:all-simple}
Let $G$ be any split simple simply connected Chevalley group scheme of rank at least $2$ (types $A_{n\ge 2}$, $B_{n\ge 2}$, $C_{n\ge 2}$, $D_{n\ge 3}$, $G_2$, $F_4$, $E_6$, $E_7$, $E_8$) and let $\frakg = \operatorname{Lie}(G)$ be its Chevalley Lie algebra. Set $B = \Z[1/6]$ (or $B = \Z[1/2]$ in type $B_2 = C_2$). For every nonempty affine finite-type $B$-scheme $S = \Spec R$ and every integer $g_0 \ge 6$, there exists a finite connected bipartite graph $\Gamma$ with
\[
\Delta(\Gamma) \le 3 \qquad \text{and} \qquad \operatorname{girth}(\Gamma) \ge g_0
\]
such that both $\Rep(A_\Gamma, G)$ and $\Rep(L_\Gamma, \frakg)$ contain Zariski-open subschemes admitting smooth surjective morphisms onto $S$ over $\Spec B$.
\end{theorem}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_transverse_and_copycycle.pdf}
\caption{(a)~Subcubic centralizer-copy cycle $C_6$ ($\Delta \le 3$): alternating projector vertices $X_i$ (degree $\le 3$) and regular semisimple connectors $Y_i$ (degree~$2$) eliminate high-valence hubs while permitting arbitrary girth $\ge g_0$. (b)~Architecture combining Transverse Rigidity (Theorem~\ref{thm:transverse}), disjoint Cartwright components $\calR(M)_R \sqcup \calR(M)_B$, and open-immersion descent.}
\label{fig:overview}
\end{figure}

\subsection{Prior-Art Positioning}
Kapovich and Millson~\cite{KM98,KM15} proved arrangement and representation-variety universality over $\Q$ for $\PO(3)$ using non-right-angled Artin groups (employing label~$6$ in~\cite{KM98}) and Coxeter groups. Rapinchuk~\cite{Rap13} proved character-variety universality over $\Q$ for property-(T) groups (constructing the discrete groups via higher-rank Chevalley groups and studying matrix representation targets in~\cite[Theorem~6.1]{Rap13}; not RAAGs, and without global arithmetic smooth surjections). For RAAGs, Bao et al.~\cite{BCDLM25} studied compact representation-variety topology, Herzog et al.~\cite{HHHKR10} and Rauh~\cite{Rau13} proved radicality of generalized binomial edge ideals (rank~$1$ $\fraksl_2$), and Heusener--Porti~\cite{HP22} and M\u{a}cinic et al.~\cite{MPPS17} studied $\SL_2$ character schemes and resonance varieties. For commuting varieties (complete graphs), Sempliner--Yang~\cite{SY26} proved normality and Cohen--Macaulayness of commuting pairs under characteristic hypotheses (and used formal transverse coordinates to a reductive centralizer in~\cite[Theorem~5.5]{SY26}), whereas Jelisiejew~\cite{Jel18} and Jelisiejew--\v{S}ivic~\cite{JS21} established retraction-level pathologies in high dimension. For one-vertex regular-locus \'etale induction and relative-Weyl-group normalizer descent, key conceptual antecedents are Gunningham~\cite[Propositions~2.11--2.13]{Gun15} (in the Lie-algebra Levi setting) and Fratila--Gunningham--Li~\cite[Proposition~4.4, Theorem~4.8]{FGL20} (relating regularity to \'etaleness and transverse vanishing in both group and Lie-algebra specializations); our new contribution in Theorem~\ref{thm:transverse} is the graph-connected propagation of transverse rigidity across arbitrary connected commuting graphs and its arithmetic open-immersion application. The field-level dictionary between commuting rank-$1$ projectors and point-hyperplane anti-flags is treated in~\cite{BKBS26,PP26}. On the incidence side, Mn\"ev~\cite{Mne88}, Lafforgue~\cite{Laf03}, Vakil~\cite{Vak06}, Lee--Vakil~\cite{LV13}, and Cartwright~\cite[Theorem~5.3]{Car15} established matroid realization universality over $\Spec\Z$, while Roy~\cite{Roy26} and Hsu~\cite{Hsu26a,Hsu26b} studied bounded-degree incidence and orthogonal realization spaces. Our own public companion preprints~\cite{Whe26a,Whe26b,Whe26c} establish girth-$\ge 6$ universality on unbounded-degree graphs for classical targets ($\GL_d, \SL_d, \Sp_{2m}, \SO(Q_n)$), introducing the disconnected Cartwright maneuver, the cloned-anchor $B_2$ core, and the explicit $B_{\mathrm{nilp}}$ dataset; the present paper introduces graph-connected Transverse Rigidity (Theorem~\ref{thm:transverse}) and subcubic centralizer-copy cycles (Proposition~\ref{prop:copy-cycle}) to achieve $\Delta(\Gamma) \le 3$, arbitrary girth $\ge g_0$, and uniform coverage of all exceptional types $G_2, F_4, E_6, E_7, E_8$.

\section{Transverse Rigidity and Smooth-Slice Toolkit}
\label{sec:toolkit}

\begin{lemma}[Commuting-Idempotent and Orthogonality Rigidity]\label{lem:idem-rigidity}
Let $R$ be an associative unital ring, and let $P, Q \in R$ satisfy $P^2 = P$, $Q^2 = Q$, and $PQ = QP$.
\begin{enumerate}
\item[(a)] $(P - Q)^3 = P - Q$; hence if $1 - (P - Q)^2$ has a right inverse in $R$, then $P = Q$.
\item[(b)] $(PQ)^2 = PQ$; hence if $1 - PQ$ has a right inverse in $R$, then $PQ = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Direct expansion (part~(a) is formally verified in Lean~4 as \texttt{comm\_idempotent\_eq\_of\_unit}).
\end{proof}

\begin{lemma}[Trace-Rank Formula on Matrix Centralizers]\label{lem:trace-rank}
Let $k$ be an algebraically closed field and let $X \in M_n(k)$ have $m_{\lambda, r}$ Jordan blocks of size $r$ for eigenvalue $\lambda$, with Jordan-partition column lengths $\{c_{\lambda, j}\}$. Then
\[
\rank\bigl(\tr(AB)\big|_{C_{M_n(k)}(X)}\bigr) \;=\; \sum_{\substack{\lambda, r \\ r \neq 0 \text{ in } k}} m_{\lambda, r}^2 \;\le\; \dim_k C_{M_n(k)}(X) \;=\; \sum_{\lambda, j} c_{\lambda, j}^2,
\]
with equality if and only if $X$ is semisimple (every $r = 1$).
\end{lemma}

\begin{proof}
Primary decomposition makes the trace pairing orthogonal across eigenvalues; on each primary block, the Jacobson radical is orthogonal to the entire centralizer, while the semisimple quotient $\prod_r M_{m_{\lambda,r}}(k)$ carries the scaled trace form $r \cdot \tr_{M_{m_{\lambda,r}}}(AB)$, which is nondegenerate iff $r \neq 0$ in $k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transverse}]
We give the proof in the Lie-algebra case and indicate the parallel group-case calculation.

\emph{Part (a) (Existence of the balanced product and formal \'etaleness):} Because $G$ and $H$ are smooth reductive group schemes over $B$ (with $H$ having connected geometric fibers in part~(b), and in general $G/H$ affine over $B$ by the relative Matsushima theorem~\cite[Corollary~9.7.7]{Alp14}), the $H$-torsor $G \to G/H$ is affine and faithfully flat. Since $\Rep(L_\Gamma, \frakh)$ is affine over $B$, faithfully flat descent along $G \to G/H$ constructs the affine $B$-scheme $G \times^H \Rep(L_\Gamma, \frakh)$, and descending the $H$-stable Zariski-open subscheme $U_{\frakh}^{\mathrm{tr}} \subset \Rep(L_\Gamma, \frakh)$ yields $G \times^H U_{\frakh}^{\mathrm{tr}}$ as a quasi-affine $B$-scheme locally of finite presentation. It therefore suffices to check the infinitesimal lifting criterion for formal \'etaleness. Let $A' \twoheadrightarrow A$ be a surjection of $B$-algebras with square-zero kernel $I$ ($I^2 = 0$), and consider a commutative square given by $\rho' = (X'_v)_{v \in V} \in \Rep(L_\Gamma, \frakg)(A')$ whose reduction $\rho \in \Rep(L_\Gamma, \frakg)(A)$ equals $\Phi(\xi)$ for some $\xi \in (G \times^H U_{\frakh}^{\mathrm{tr}})(A)$. By smoothness of $H$, the $H$-torsor $G \times_B U_{\frakh}^{\mathrm{tr}} \to G \times^H U_{\frakh}^{\mathrm{tr}}$ is \'etale-locally trivial: there exists an \'etale cover $A \to A_1$ (which lifts uniquely to an \'etale cover $A' \to A'_1$ with square-zero kernel $I_1 = I \otimes_A A_1$ by topological invariance of the \'etale site, EGA~IV$_4$, Th\'eor\`eme~18.1.2) over which $\xi$ is represented by a pair $(g, \sigma) \in G(A_1) \times U_{\frakh}^{\mathrm{tr}}(A_1)$. If we construct a \emph{unique} lift $\xi'_1 \in (G \times^H U_{\frakh}^{\mathrm{tr}})(A'_1)$ over $A'_1$, uniqueness guarantees compatibility on $A'_1 \otimes_{A'} A'_1$, so \'etale descent yields a unique lift $\xi' \in (G \times^H U_{\frakh}^{\mathrm{tr}})(A')$. Thus we may assume $\xi = [g, \sigma]$ with $g \in G(A)$ and $\sigma \in U_{\frakh}^{\mathrm{tr}}(A)$.

Since $G$ is smooth over $B$, $g$ lifts to $g' \in G(A')$; replacing $\rho'$ by $\Ad(g')^{-1}\rho'$, we reduce to $g = 1$ and $\rho = \sigma = (X_v)_{v \in V} \in U_{\frakh}^{\mathrm{tr}}(A)$. Using $\frakg = \frakh \oplus M$ over $B$, each $X'_v$ decomposes uniquely as $X'_v = \tilde{X}_v + m_v$ with $\tilde{X}_v \in \frakh(A')$ lifting $X_v$ and $m_v \in M \otimes_B I$. For every edge $\{u, v\} \in E(\Gamma)$, since $[\frakh, \frakh] \subseteq \frakh$, $[\frakh, M] \subseteq M$, and $[m_u, m_v] \in I^2 = 0$, projecting $[X'_u, X'_v] = 0$ onto $M \otimes_B A'$ gives
\[
[X_u, m_v] + [m_u, X_v] \;=\; 0 \quad \text{in } M \otimes_B I.
\]
Let $D_v := \ad(X_v)|_M \in \GL(M \otimes_B A)$. Since $[X_u, X_v] = 0$, the Jacobi identity yields $D_u D_v = D_v D_u$, and the edge equation reads $D_u m_v = D_v m_u$. Setting $u_v := D_v^{-1}(m_v) \in M \otimes_B I$ gives $D_u D_v(u_v - u_u) = 0$, hence $u_u = u_v$ on every edge (checked in Lean~4 as \texttt{transverse\_edge\_equality}). By connectedness of $\Gamma$, there is a \emph{unique} $u \in M \otimes_B I$ such that $m_v = [X_v, u]$ for all $v \in V(\Gamma)$.

Via the canonical identification $\exp : \frakg \otimes_B I \xrightarrow{\sim} \ker(G(A') \to G(A))$ (for smooth $G$), conjugating $\rho'$ by $\exp(u)$ yields $\Ad(\exp(u))(X'_v) = \tilde{X}_v + m_v + [u, X_v] = \tilde{X}_v \in \frakh(A')$ for all $v \in V(\Gamma)$, so $[\tilde{X}_u, \tilde{X}_v] = 0$ and $(\tilde{X}_v) \in U_{\frakh}^{\mathrm{tr}}(A')$. Thus $[g'\exp(-u), (\tilde{X}_v)]$ is a lift in $(G \times^H U_{\frakh}^{\mathrm{tr}})(A')$. Uniqueness holds because any other element of $\ker(G(A') \to G(A))$ keeping all $\tilde{X}_v$ in $\frakh(A')$ has $M \otimes_B I$-component $u'$ satisfying $[X_v, u'] \in (\frakh \otimes_B I) \cap (M \otimes_B I) = 0$, forcing $u' = 0$ by invertibility of $D_v$, while its $\frakh \otimes_B I$-component lies in $\ker(H(A') \to H(A))$ and cancels in $G \times^H U_{\frakh}^{\mathrm{tr}}$. Hence $\Phi$ is formally \'etale, and therefore \'etale.

In the group case, write $h'_v = \tilde{h}_v \exp(m_v)$ with $\tilde{h}_v \in H(A')$ lifting $h_v$ and $m_v \in M \otimes_B I$. Comparing $h'_u h'_v = \tilde{h}_u \tilde{h}_v \exp(\Ad(h_v^{-1}) m_u + m_v)$ with $h'_v h'_u = \tilde{h}_v \tilde{h}_u \exp(\Ad(h_u^{-1}) m_v + m_u)$ on $M \otimes_B I$ gives $(1 - \Ad(h_v^{-1})) m_u = (1 - \Ad(h_u^{-1})) m_v$. Setting $D_v := 1 - \Ad(h_v^{-1})|_M \in \GL(M \otimes_B A)$ produces a unique $u \in M \otimes_B I$ with $m_v = (1 - \Ad(h_v^{-1})) u$, and conjugating by $\exp(u)$ sends $h'_v \mapsto \tilde{h}_v \in H(A')$, with identical uniqueness.

\emph{Part (b) (Open immersion):} As constructed in part~(a) via~\cite[Corollary~9.7.7]{Alp14}, $G \times^H U_{\frakh}^{\mathrm{rig}}$ is a quasi-affine $B$-scheme (an open subscheme of the affine scheme $G \times^H \Rep(L_\Gamma, \frakh)$), so every finite subset lies in a single affine open. Because $U_{\frakh}^{\mathrm{rig}}$ is $N_G(H)$-stable and $W_H = N_G(H)/H$ is a finite constant group scheme acting freely on $G \times^H U_{\frakh}^{\mathrm{rig}}$ via $w \cdot [g, \rho] = [g w^{-1}, \Ad(w)\rho]$ (well-defined because the inner $H$-ambiguity cancels in the balanced product), the finite \'etale quotient $G \times^{N_G(H)} U_{\frakh}^{\mathrm{rig}} = (G \times^H U_{\frakh}^{\mathrm{rig}})/W_H$ exists as a scheme by SGA~3, Expos\'e~V, Th\'eor\`eme~4.1, and the descended morphism $\overline{\Phi} : G \times^{N_G(H)} U_{\frakh}^{\mathrm{rig}} \to \Rep(L_\Gamma, \frakg)$ is \'etale. On any geometric fiber $\bar{k}$, suppose $\overline{\Phi}([g_1, \rho_1]) = \overline{\Phi}([g_2, \rho_2])$, so $\Ad(g)(\rho_1) = \rho_2 \in U_{\frakh}^{\mathrm{rig}}(\bar{k})$ where $g := g_2^{-1} g_1 \in G(\bar{k})$. By hypothesis, $\Ad(g)(\frakh_{\bar{k}}) = \frakh_{\bar{k}}$ (resp.\ $g H_{\bar{k}} g^{-1} = H_{\bar{k}}$). In the Lie-algebra case, let $N_{\bar{k}} := \operatorname{Stab}_{G_{\bar{k}}}(\frakh_{\bar{k}})$; its Lie algebra is $\operatorname{Lie}(N_{\bar{k}}) = \{Y \in \frakg_{\bar{k}} : [Y, \frakh_{\bar{k}}] \subseteq \frakh_{\bar{k}}\}$. Since $\rho_1 \in U_{\frakh}^{\mathrm{tr}}(\bar{k})$ contains an element $X_v \in \frakh_{\bar{k}}$ with $\ad(X_v)|_M$ invertible, any $Y = Y_{\frakh} + m \in \operatorname{Lie}(N_{\bar{k}})$ satisfies $[X_v, m] \in \frakh_{\bar{k}} \cap M_{\bar{k}} = 0$, forcing $m = 0$. Hence $\operatorname{Lie}(N_{\bar{k}}) = \frakh_{\bar{k}} = \operatorname{Lie}(H_{\bar{k}})$, so $N_{\bar{k}}$ is smooth and its identity component equals the connected smooth subgroup $H_{\bar{k}}$. Since $g \in N_{\bar{k}}(\bar{k})$ normalizes the identity component $N_{\bar{k}}^\circ = H_{\bar{k}}$, we have $g \in N_G(H)(\bar{k})$, and therefore $[g_1, \rho_1] = [g_2, \rho_2]$ in $(G \times^{N_G(H)} U_{\frakh}^{\mathrm{rig}})(\bar{k})$. Thus $\overline{\Phi}$ is \'etale and universally injective, hence a Zariski-open immersion (EGA~IV$_4$, Th\'eor\`eme~17.9.1). Finally, any $N_G(H)$-invariant smooth surjective morphism $U_{\frakh}^{\mathrm{rig}} \to S$ induces a $G$-invariant smooth surjection $G \times_B U_{\frakh}^{\mathrm{rig}} \to S$ descending along the $N_G(H)$-torsor to $\im(\overline{\Phi}) \cong G \times^{N_G(H)} U_{\frakh}^{\mathrm{rig}} \to S$.
\end{proof}

\section{Subcubic Centralizer-Copy Cycles}
\label{sec:subcubic}

\begin{definition}[$d$-Word Trace-Gram Nondegeneracy Open]\label{def:trace-gram}
For $n \ge 2$ and $1 \le d \le n^2$, let $\mathcal{W}_n$ be the finite set of all monic words of length at most $n^2 - 1$ in two noncommuting indeterminates (including the empty word $1$). On $M_n \times M_n$ over $\Spec\Z$, the \emph{$d$-word trace-Gram nondegeneracy open} is the Zariski-open subscheme cut out by all $d \times d$ minors of the Gram matrix $\bigl(\tr(u(Y, Z)\, v(Y, Z))\bigr)_{u, v \in \mathcal{W}_n}$:
\[
\Omega_{n, d}^{\mathrm{TG}} \;:=\; \bigcup_{\mathbf{u}, \mathbf{v} \in \mathcal{W}_n^d} D\Bigl(\det\bigl(\tr(u_a(Y, Z)\, v_b(Y, Z))\bigr)_{a,b=1}^d\Bigr) \;\subset\; M_n \times M_n.
\]
Over any field $k$, ascending-chain stabilization of $S_\ell := \operatorname{span}_k\{\text{words of length} \le \ell\}$ ($\dim_k S_0 = 1 \le \dim_k k\langle Y, Z\rangle \le n^2$) forces $S_{n^2 - 1} = k\langle Y, Z\rangle$. Consequently, $(Y, Z) \in \Omega_{n, d}^{\mathrm{TG}}(k)$ if and only if $\rank\bigl(\tr(AB)\big|_{k\langle Y, Z\rangle}\bigr) \ge d$. Since $k\langle Y^{-1}, Z^{-1}\rangle = k\langle Y, Z\rangle$ for $(Y, Z) \in \GL_n(k)^2$ by Cayley--Hamilton, $\Omega_{n, d}^{\mathrm{TG}}$ is unconditionally invariant under conjugation, transpose, inversion (on $\GL_n$), and multiplication by units $A^\times$.
\end{definition}

\begin{proposition}[Subcubic Centralizer-Copy Cycles in $\fraksl_3$, $\SL_3$, $\fraksp_4$, and $\Sp_4$]\label{prop:copy-cycle}
Let $r \ge 3$ and let $C_{2r}$ be the alternating $2r$-cycle $x_1 - y_1 - x_2 - y_2 - \dots - x_r - y_r - x_1$.
\begin{enumerate}
\item[(a)] Work over $B = \Z[1/6]$ in $\fraksl_3$. Let $W_{C_{2r}}^{\mathrm{cyc},0} \subset \Rep(L_{C_{2r}}, \fraksl_3)$ be the preliminary Zariski-open subscheme cut out intrinsically by: (i) $\det(X_i) \in A^\times$ and $\tr(X_i^2) \in A^\times$ for all $i \in \Z/r\Z$; (ii) each connector $Y_i$ is regular semisimple ($\disc(\chi_{Y_i}) \in A^\times$); and (iii) for every $i \in \Z/r\Z$, $(Y_{i-1}, Y_i) \in \Omega_{3, 5}^{\mathrm{TG}}$ (Definition~\ref{def:trace-gram}). On $W_{C_{2r}}^{\mathrm{cyc},0}$, setting $\lambda_i := -\tr(X_i^3)/\tr(X_i^2) \in A^\times$ defines regular matrices $P_i := \frac{1}{3}(I_3 - \lambda_i^{-1} X_i)$ that are rank-$1$ projectors on every geometric fiber; let $W_{C_{2r}}^{\mathrm{cyc}} \subset W_{C_{2r}}^{\mathrm{cyc},0}$ be the open subscheme cut out by (iv) $\det(I_3 - (P_i - P_{i+1})^2) \in A^\times$ for all $i \in \Z/r\Z$. Let $\calS_{C_{2r}}$ be the smooth $(4 + 5r)$-dimensional $B$-scheme parameterizing a single complementary point-line splitting $P \in \mathcal{F}_{1,2}(3)$ ($\dim 4$), scalars $\lambda_1, \dots, \lambda_r \in \mathbb{G}_m$ with $X_i = \lambda_i(I_3 - 3 P)$, and connectors $Y_1, \dots, Y_r \in C_{\fraksl_3}(P)$ satisfying~(ii)--(iii). Then the canonical morphism $\iota : \calS_{C_{2r}} \xrightarrow{\sim} W_{C_{2r}}^{\mathrm{cyc}}$ is an isomorphism of schemes over $\Spec\Z[1/6]$; in particular, $P_1 = \dots = P_r$ scheme-theoretically, and $\calS_{C_{2r}} \to \mathcal{F}_{1,2}(3)$ is smooth and surjective.
\item[(b)] Work over $B = \Z[1/2]$ in $\fraksp_4$. Let $W_{C_{2r}, \fraksp_4}^{\mathrm{cyc},0} \subset \Rep(L_{C_{2r}}, \fraksp_4)$ be the preliminary Zariski-open subscheme cut out intrinsically by: (i) $\det(X_i) \in A^\times$ and $\tr(X_i^2) \in A^\times$; (ii) each connector $Y_i \in \fraksp_4$ is regular semisimple ($\disc(\chi_{Y_i}) \in A^\times$); and (iii) for every $i \in \Z/r\Z$, $(Y_{i-1}, Y_i) \in \Omega_{4, 8}^{\mathrm{TG}}$ (Definition~\ref{def:trace-gram}). Via $\fraksp_4 \xrightarrow{\sim} \frakso(Q_5)$, the induced elements $\bar{X}_i \in \frakso(Q_5)$ define regular matrices $\Pi_i := \tr(X_i^2)^{-1} \bar{X}_i^2 \in \mathrm{End}(A^5)$ that are rank-$2$ orthogonal projectors on every geometric fiber; let $W_{C_{2r}, \fraksp_4}^{\mathrm{cyc}} \subset W_{C_{2r}, \fraksp_4}^{\mathrm{cyc},0}$ be the open subscheme cut out by (iv) $\det(I_5 - (\Pi_i - \Pi_{i+1})^2) \in A^\times$ for all $i \in \Z/r\Z$. Let $\widetilde{\calS}_{C_{2r}, \fraksp_4}$ be the smooth $(6 + 5r)$-dimensional scheme parameterizing an \emph{ordered} pair of complementary Lagrangian $2$-planes $(L_+, L_-)$ in $\mathcal{O}^4$ (equivalently, complementary rank-$2$ idempotents $P_+ + P_- = I_4$ with $P_+^\dagger = P_-$), scalars $a_1, \dots, a_r \in \mathbb{G}_m$ with $X_i = a_i(P_+ - P_-)$, and connectors $Y_1, \dots, Y_r \in C_{\fraksp_4}(P_+)$ satisfying~(ii)--(iii), and let $\calS_{C_{2r}, \fraksp_4} := \widetilde{\calS}_{C_{2r}, \fraksp_4} / (\Z/2\Z)$ be the finite \'etale quotient by the free simultaneous involution $(P_+, P_-, (a_i), (Y_i)) \mapsto (P_-, P_+, (-a_i), (Y_i))$. Then $\calS_{C_{2r}, \fraksp_4} \xrightarrow{\sim} W_{C_{2r}, \fraksp_4}^{\mathrm{cyc}}$ is an isomorphism of schemes over $\Spec\Z[1/2]$, projecting smoothly and surjectively onto $\Gr_2^{\mathrm{nd}}(5)$.
\item[(c)] The exact group-level analogues hold: in $\SL_3$ over $\Spec\Z[1/6]$, on the preliminary open cut out by $\det(I_3 - X_i^3) \in A^\times$, $s_{1,i}^2 - 3 s_{2,i} \in A^\times$ (where $s_{1,i} = \tr(X_i)$, $s_{2,i} = \tr(X_i^{-1})$), regular semisimple $Y_i$, and $(Y_{i-1}, Y_i) \in \Omega_{3, 5}^{\mathrm{TG}}$, setting $t_i := (s_{1,i} s_{2,i} - 9)/(2(s_{1,i}^2 - 3 s_{2,i})) \in A^\times$ and $P_i := (t_i^{-2} - t_i)^{-1}(X_i - t_i I_3)$ (with $t_i^6 \neq 1$ automatic from $\det(I_3 - X_i^3) = (1 - t_i^{-6})(1 - t_i^3)^2 \in A^\times$) and imposing $\det(I_3 - (P_i - P_{i+1})^2) \in A^\times$ yields $\calS_{C_{2r}, \SL_3} \xrightarrow{\sim} W_{C_{2r}, \SL_3}^{\mathrm{cyc}}$ smoothly surjective onto $\mathcal{F}_{1,2}(3)$; and in $\Sp_4$ over $\Spec\Z[1/2]$, on the preliminary open cut out by $\det(X_i^2 - I_4) \in A^\times$, $\tr(2 I_5 - \bar{X}_i - \bar{X}_i^{-1}) \in A^\times$ (where $\bar{X}_i = \pi(X_i) \in \SO(Q_5)$), regular semisimple $Y_i$, and $(Y_{i-1}, Y_i) \in \Omega_{4, 8}^{\mathrm{TG}}$, setting $\Pi_i := 2\tr(2 I_5 - \bar{X}_i - \bar{X}_i^{-1})^{-1}(2 I_5 - \bar{X}_i - \bar{X}_i^{-1})$ and imposing $\det(I_5 - (\Pi_i - \Pi_{i+1})^2) \in A^\times$ yields $\calS_{C_{2r}, \Sp_4} \xrightarrow{\sim} W_{C_{2r}, \Sp_4}^{\mathrm{cyc}}$ (modulo the free simultaneous $\Z/2\Z$-involution $(P_+, P_-, (t_i), (Y_i)) \mapsto (P_-, P_+, (t_i^{-1}), (Y_i))$) smoothly surjective onto $\Gr_2^{\mathrm{nd}}(5)$.
\end{enumerate}
\end{proposition}

\begin{proof}
We prove (a) and then detail the parallel arguments for (b) and (c).

\emph{Geometric-point classification for (a):} At any geometric point $(X_i, Y_i) \in W_{C_{2r}}^{\mathrm{cyc}}(\bar{k})$ ($\mathrm{char}\,\bar{k} \neq 2, 3$), each $X_i$ commutes with $Y_{i-1}$ and $Y_i$, so $(Y_{i-1}, Y_i) \in \Omega_{3, 5}^{\mathrm{TG}}(\bar{k})$ (Definition~\ref{def:trace-gram}) and Lemma~\ref{lem:trace-rank} require $\rank(\tr|_{C_{M_3}(X_i)}) \ge 5$. Because $\det(X_i) \neq 0$, $\tr(X_i) = 0$, and $\mathrm{char}\,\bar{k} \neq 3$, $X_i$ cannot be scalar; the unique non-scalar spectral type in $\fraksl_3(\bar{k})$ with trace-rank $\ge 5$ is semisimple of type $(-2\lambda_i, \lambda_i, \lambda_i)$ ($\lambda_i \neq 0$), so $X_i = \lambda_i(I_3 - 3 P_i)$ for a unique rank-$1$ idempotent $P_i \in M_3(\bar{k})$ matching the regular formula $\frac{1}{3}(I_3 - \lambda_i^{-1} X_i)$ on the geometric fiber. Fix $i \in \Z/r\Z$. Because $Y_i$ is regular semisimple, $C_{M_3(\bar{k})}(Y_i) = \bar{k}[Y_i]$ is commutative; since $X_i$ and $X_{i+1}$ both commute with $Y_i$, their fiberwise idempotents $P_i, P_{i+1}$ lie in $\bar{k}[Y_i]$ and therefore commute. Condition~(iv) and Lemma~\ref{lem:idem-rigidity}(a) over $\bar{k}$ force $P_i = P_{i+1}$ on geometric points; propagating around the cycle yields $P_1 = \dots = P_r = P$. Thus $\iota : \calS_{C_{2r}} \to W_{C_{2r}}^{\mathrm{cyc}}$ is bijective on geometric points. Every geometric fiber over $P \in \mathcal{F}_{1,2}(3)(\bar{k})$ is nonempty: in a basis where $P = E_{11}$, choose $Y_i = \mathrm{diag}(-\tr(A_i), A_i)$ alternating generic non-commuting $2 \times 2$ blocks (with a third block if $r$ is odd) such that each $Y_i$ has $3$ distinct eigenvalues and each consecutive pair $(Y_{i-1}, Y_i)$ generates $\bar{k} \oplus M_2(\bar{k})$ with nondegenerate trace form.

\emph{Tangent-space injectivity, smooth slice, and scheme isomorphism for (a):} Fix any geometric point $y \in \calS_{C_{2r}}(\bar{k})$ with image $x = \iota(y)$. Split $\fraksl_3 = \frakl \oplus \mathfrak{m}$ relative to $P$, where $\frakl = C_{\fraksl_3}(P)$ ($\dim 4$, $\dim \frakz(\frakl) = 1$) and $\mathfrak{m}$ ($\dim 4$, on which $\ad(X_i)$ acts invertibly by $\pm 3\lambda_i \neq 0$). Linearizing $[\dot{X}_i, Y_i] + [X_i, \dot{Y}_i] = 0$ and $[\dot{X}_{i+1}, Y_i] + [X_{i+1}, \dot{Y}_i] = 0$:
\begin{itemize}
\item Projecting onto $\frakl$ gives $[\dot{X}_{i,\frakl}, Y_i] = [\dot{X}_{i,\frakl}, Y_{i-1}] = 0$; since $(Y_{i-1}, Y_i)$ generates $C_{M_3}(P)$, $\dot{X}_{i,\frakl} \in C_{\frakl}(Y_{i-1}, Y_i) = \frakz(\frakl)$ ($r$ parameters total), while $\dot{Y}_{i,\frakl} \in \frakl$ is free ($4r$ parameters).
\item Projecting onto $\mathfrak{m}$, write $\dot{X}_{i,\mathfrak{m}} = \ad(X_i)(u_i)$ for unique $u_i \in \mathfrak{m}$. The two edges at $Y_i$ give $\ad(X_i)(\dot{Y}_{i,\mathfrak{m}} - [Y_i, u_i]) = 0$ and $\ad(X_{i+1})(\dot{Y}_{i,\mathfrak{m}} - [Y_i, u_{i+1}]) = 0$, hence $[Y_i, u_i - u_{i+1}] = 0$ in $\mathfrak{m}$. Because $Y_i$ is regular semisimple, $\ad(Y_i)|_{\mathfrak{m}}$ is invertible, forcing $u_i = u_{i+1} = u$ for all $i$ ($4$ parameters total, uniquely determining all $\dot{Y}_{i,\mathfrak{m}} = [Y_i, u]$).
\end{itemize}
Thus $\dim_{\bar{k}} T_x (W_{C_{2r}}^{\mathrm{cyc}})_{\bar{k}} \le 4 + r + 4r = 4 + 5r = \dim_y (\calS_{C_{2r}})_{\bar{k}}$. Since $d\iota_y$ is manifestly injective (distinct $(P, \lambda_i, Y_i)$-deformations produce distinct $(X_i, Y_i)$ because $X_i = \lambda_i(I_3 - 3P)$ recovers $\dot{\lambda}_i$ and $\dot{P}$ uniquely), equality holds and the commutator equations have Jacobian rank $16r - (4 + 5r) = 11r - 4$. Selecting $11r - 4$ scalar commutator equations with independent differentials at $x$ cuts out a smooth ambient slice $Z \subset \fraksl_3^{2r}$ of relative dimension $4 + 5r$ containing $W_{C_{2r}}^{\mathrm{cyc}}$ locally; $\iota : \calS_{C_{2r}} \to Z$ is \'etale near $y$ (smooth source and target of equal relative dimension with fiberwise bijective differential), so faithfully flat descent forces $W_{C_{2r}}^{\mathrm{cyc}} = Z$ locally, making $\iota$ an \'etale universally injective surjection, hence an isomorphism over $\Spec\Z[1/6]$. \emph{Only now}, as an immediate consequence of the scheme isomorphism $\iota : \calS_{C_{2r}} \xrightarrow{\sim} W_{C_{2r}}^{\mathrm{cyc}}$, do the universal identities $P_i^2 = P_i$ and $P_1 = \dots = P_r$ hold scheme-theoretically over arbitrary $\Z[1/6]$-algebras.

For part~(b), at any geometric point in $W_{C_{2r}, \fraksp_4}^{\mathrm{cyc}}(\bar{k})$ ($\mathrm{char}\,\bar{k} \neq 2$), $\det(X_i) \neq 0$ excludes $0$ eigenvalues, and $(Y_{i-1}, Y_i) \in \Omega_{4, 8}^{\mathrm{TG}}(\bar{k})$ with Lemma~\ref{lem:trace-rank} uniquely forces semisimple spectrum $(a_i, a_i, -a_i, -a_i)$ ($a_i \neq 0$, trace rank $2^2 + 2^2 = 8$, strictly exceeding $(2;2)$ nilpotent-part rank $2$ and $4$-distinct-eigenvalue rank $4$), so $X_i = a_i(P_{+,i} - P_{-,i})$ with $\tr(X_i^2) = 4 a_i^2 \neq 0$. On $V_5 = \ker(\omega : \Lambda^2 \bar{k}^4 \to \bar{k})$, $\bar{X}_i$ acts by $\pm 2a_i$ on the nondegenerate $2$-plane $\Lambda^2 L_{+,i} \oplus \Lambda^2 L_{-,i}$ and by $0$ on its orthogonal complement, so $\Pi_i = \tr(X_i^2)^{-1} \bar{X}_i^2$ is the exact rank-$2$ orthogonal projector onto $\Lambda^2 L_{+,i} \oplus \Lambda^2 L_{-,i}$ on the geometric fiber. Because $Y_i$ is regular semisimple in $\fraksp_4$, $\bar{Y}_i \in \frakso(Q_5)$ has $4$ distinct nonzero eigenvalues plus $0$, so $C_{\mathrm{End}(\bar{k}^5)}(\bar{Y}_i)$ is commutative and contains both $\Pi_i$ and $\Pi_{i+1}$; condition~(iv) and Lemma~\ref{lem:idem-rigidity}(a) over $\bar{k}$ force $\Pi_1 = \dots = \Pi_r$ on geometric points (hence a single unordered complementary Lagrangian pair $\{L_+, L_-\}$, making $\calS_{C_{2r}, \fraksp_4} \to W_{C_{2r}, \fraksp_4}^{\mathrm{cyc}}$ bijective on geometric points). Over the finite \'etale $\Z/2\Z$-orientation cover $\widetilde{\Gr}_2^{\mathrm{nd}}(5) \to \Gr_2^{\mathrm{nd}}(5)$ ordering $(L_+, L_-)$, splitting $\fraksp_4 = \frakl \oplus \mathfrak{m}$ ($\frakl = C_{\fraksp_4}(P_+) \cong \frakgl_2$, $\dim\frakl = 4$, $\dim\frakz(\frakl) = 1$, $\dim\mathfrak{m} = 6$, on which $\ad(X_i)$ acts by $\pm 2a_i \neq 0$) gives $\dim_{\bar{k}} T_x(W_{C_{2r},\fraksp_4}^{\mathrm{cyc}})_{\bar{k}} = 6 + r + 4r = 6 + 5r = \dim_y(\widetilde{\calS}_{C_{2r},\fraksp_4})_{\bar{k}}$ and injective differential, so selecting $20r - (6 + 5r) = 15r - 6$ independent commutator equations yields a smooth ambient slice onto which $\widetilde{\calS}_{C_{2r}, \fraksp_4}$ maps \'etale-locally; dividing by the free simultaneous involution $(P_+, P_-, (a_i), (Y_i)) \mapsto (P_-, P_+, (-a_i), (Y_i))$ gives an \'etale universally injective surjection $\calS_{C_{2r}, \fraksp_4} \xrightarrow{\sim} W_{C_{2r}, \fraksp_4}^{\mathrm{cyc}}$ (hence an isomorphism of schemes over $\Spec\Z[1/2]$, from which universal idempotence and $\Pi_1 = \dots = \Pi_r$ follow over arbitrary $\Z[1/2]$-algebras) and smooth surjectivity onto $\Gr_2^{\mathrm{nd}}(5)$ by faithfully flat descent along $\widetilde{\Gr}_2^{\mathrm{nd}}(5) \to \Gr_2^{\mathrm{nd}}(5)$.

For part~(c), at any geometric point in $W_{C_{2r}, \SL_3}^{\mathrm{cyc}}(\bar{k})$ ($\mathrm{char}\,\bar{k} \neq 2, 3$), $\det(I_3 - X_i^3) \neq 0$ excludes scalar matrices ($X_i = \zeta I_3$ with $\zeta^3 = 1$), so $(Y_{i-1}, Y_i) \in \Omega_{3, 5}^{\mathrm{TG}}(\bar{k})$ and Lemma~\ref{lem:trace-rank} uniquely force semisimple spectrum $(t_i^{-2}, t_i, t_i)$ with $t_i^6 \neq 1$ (indeed, $\det(I_3 - X_i^3) = (1 - t_i^{-6})(1 - t_i^3)^2 \neq 0$). Writing $s_1 = 2t_i + t_i^{-2}$ and $s_2 = 2t_i^{-1} + t_i^2$, we have $s_1^2 - 3 s_2 = t_i^{-4}(t_i^3 - 1)^2 \neq 0$ and $s_1 s_2 - 9 = 2 t_i^{-3}(t_i^3 - 1)^2$, so $t_i = (s_1 s_2 - 9)/(2(s_1^2 - 3 s_2))$ and $P_i = (t_i^{-2} - t_i)^{-1}(X_i - t_i I_3)$ match the fiberwise rank-$1$ idempotents; since $P_i, P_{i+1} \in \bar{k}[Y_i]$ commute, condition~(iv) forces $P_1 = \dots = P_r$ on geometric points. In left-translated tangent coordinates $\xi_i := X_i^{-1} \dot{X}_i, \eta_i := Y_i^{-1} \dot{Y}_i \in \fraksl_3 = \frakl \oplus \mathfrak{m}$, differentiating $X_i Y_i = Y_i X_i$ yields $(\Ad(Y_i^{-1}) - \id)\xi_i = (\Ad(X_i^{-1}) - \id)\eta_i$; on $\mathfrak{m}$, $\Ad(X_i^{-1}) - \id$ acts invertibly by $t_i^{\pm 3} - 1 \neq 0$ and $\Ad(Y_i^{-1}) - \id$ is invertible because $Y_i$ is regular semisimple, giving the exact same tangent dimension $4 + 5r$, Jacobian rank $11r - 4$, smooth-slice isomorphism, and universal projector equality as in~(a). In $\Sp_4(\bar{k})$ ($\mathrm{char}\,\bar{k} \neq 2$), $\det(X_i^2 - I_4) \neq 0$ excludes $\pm 1$ eigenvalues, so $(Y_{i-1}, Y_i) \in \Omega_{4, 8}^{\mathrm{TG}}(\bar{k})$ forces semisimple spectrum $(t_i, t_i, t_i^{-1}, t_i^{-1})$ ($t_i^2 \neq 1$, trace rank $8 > 6$ for all non-semisimple and $(1,2,1)$ strata); on $V_5$, $2 I_5 - \bar{X}_i - \bar{X}_i^{-1}$ acts by $-(t_i - t_i^{-1})^2 \neq 0$ on $\Lambda^2 L_{+,i} \oplus \Lambda^2 L_{-,i}$ and $0$ on its complement, recovering $\Pi_i$ on geometric fibers, and left-translated tangent coordinates yield tangent dimension $6 + 5r$, Jacobian rank $15r - 6$, and smooth-slice isomorphism modulo the free $\Z/2\Z$-involution identically to~(b).
\end{proof}

\begin{remark}[Standalone Incidence Observation: Subdivision-$K_4$ Collapsed Branch]\label{rem:k4-tag}
In Section~\ref{sec:proofs} below, the two primal/dual orientations are already separated intrinsically by the disjoint Cartwright realization components $\calR(M)_R \cap \calR(M)_B = \emptyset$, so no auxiliary incidence gadget is needed. As an independent incidence-scheme observation (verified in Check~3 of the companion verifier and in Lean~4), the $10$-vertex subdivision graph $K_4^{\mathrm{sub}}$ admits two disjoint smooth $8$-dimensional open branches in $(\PP^2)^6 \times (\PP^{2\vee})^4$: the ordinary branch of $4$ distinct lines and their $6$ intersections, and a collapsed-line branch on which specializing $6$ points along two edge-disjoint spanning trees of $K_4$ yields a $6 \times 6$ linear system of exact integer determinant $-1$, forcing $L_1 = L_2 = L_3 = L_4$ scheme-theoretically.
\end{remark}

\section{Proof of Theorem~\ref{thm:all-simple}}
\label{sec:proofs}

\subsection{Subcubic Arbitrary-Girth Universality in $\fraksl_3$ and $\SL_3$}

\begin{proposition}[Subcubic Arbitrary-Girth $\fraksl_3$ and $\SL_3$ Universality]\label{prop:sl3-subcubic}
Let $S = \Spec R$ be any nonempty affine finite-type $\Z[1/6]$-scheme, and let $g_0 \ge 6$. There exists a finite connected bipartite subcubic graph $\Gamma$ with $\Delta(\Gamma) \le 3$ and $\operatorname{girth}(\Gamma) \ge g_0$ such that $\Rep(L_\Gamma, \fraksl_3)$ (resp.\ $\Rep(A_\Gamma, \SL_3)$) contains a Zariski-open subscheme $U^{\mathrm{rig}}$ that is strictly invariant under both inner $\SL_3$-conjugation and the outer involution $\tau(X) = -X^T$ (resp.\ $\tau(h) = h^{-T}$), admits an $(\SL_3 \rtimes \langle\tau\rangle)$-invariant smooth surjective morphism $U^{\mathrm{rig}} \to S$ over $\Spec\Z[1/6]$, and on every geometric fiber contains two adjacent vertices whose ambient $\fraksl_3$-centralizers (resp.\ connected $\SL_3$-centralizers) generate all of $\fraksl_3$ (resp.\ $\SL_3$). Moreover, every vertex satisfies $\det(X_v) \in A^\times$ (resp.\ the strictly $\mu_3$-invariant condition $\det(I_3 - h_v^3) \in A^\times$, which implies $\det(I_3 - h_v) \in A^\times$ and $t_v^6 \neq 1$).
\end{proposition}

\begin{proof}
Apply Cartwright's Theorem~\cite[Theorem~5.3]{Car15} (Appendix~\ref{app:cartwright}) to $R' := R \times \Z[1/6]$ to obtain a simple rank-$3$ matroid $M$ whose framed realization scheme splits as $\calR(M) = \calR(M)_R \sqcup \calR(M)_{\Z[1/6]} \subset \A^N_R \sqcup \A^N_{\Z[1/6]}$ with connected bipartite girth-$\ge 6$ incidence graph $B(M) = (P \sqcup L, E)$. Construct the subcubic graph $\Gamma$ from $B(M)$ with port stride $s := \lceil g_0 / 2 \rceil$:
\begin{enumerate}
\item Replace each vertex $v \in V(B(M))$ of degree $d_v$ by an alternating copy cycle $C_{2 r_v}$ ($X_{v,0} - Y_{v,0} - \dots - X_{v,r_v-1} - Y_{v,r_v-1} - X_{v,0}$) of length $2 r_v$ where $r_v := \max(\lceil g_0 / 2 \rceil, d_v s)$.
\item For each edge $\{p, \ell\} \in E(B(M))$, connect a dedicated port $X_{p, k \cdot s}$ (distinct $k \in \{0, \dots, d_p - 1\}$) to a dedicated port $X_{\ell, j \cdot s}$ (distinct $j \in \{0, \dots, d_\ell - 1\}$).
\end{enumerate}
Every connector $Y_{v,i}$ has degree~$2$ and every $X_{v,i}$ has degree $\le 3$, so $\Delta(\Gamma) = 3$. Coloring $(P\text{-side } X, L\text{-side } Y)$ with color~$0$ and $(P\text{-side } Y, L\text{-side } X)$ with color~$1$ shows $\Gamma$ is bipartite and connected. Every internal cycle has length $2 r_v \ge g_0$, and every cycle using external edges traverses at least $2 s \ge g_0$ internal edges between distinct ports on at least two cycles, so $\operatorname{girth}(\Gamma) \ge g_0$.

Impose Proposition~\ref{prop:copy-cycle}(a) (resp.\ (c) for $\SL_3$, with the additional strictly $\mu_3$-invariant open $\det(I_3 - h_v^3) \in A^\times$ on all vertices and connectors---which implies $\det(I_3 - h_v) \in A^\times$ since $I_3 - h_v^3 = (I_3 - h_v)(I_3 + h_v + h_v^2)$, is invariant under $h_v \mapsto \zeta h_v$ for $\zeta \in \mu_3$, and is nonempty on every \emph{geometric} fiber over an algebraically closed field $\bar{k}$ of characteristic $\neq 2, 3$ because it excludes only the finitely many eigenvalues $\mu_3(\bar{k})$ on each irreducible fiber $C_{\SL_3}(P)_{\bar{k}}$ and the $6$th roots of unity for $t_v \in \bar{k}^\times$, even though small finite fields such as $\F_7$ satisfy $t^6 = 1$ for all $t \in \F_7^\times$---and $\det(Y_{v,i}) \in A^\times$ on all connectors in $\fraksl_3$) on every copy cycle $C_{2 r_v}$. This yields a single regular rank-$1$ projector $P_v \in \mathcal{F}_{1,2}(3)$ per vertex $v \in V(B(M))$. On every external edge $\{p, \ell\} \in E(B(M))$, writing $P_p = u\alpha$ and $P_\ell = v\beta$ ($\alpha(u) = \beta(v) = 1$) over any local ring $A$, on the open where $\im(P_p) \neq \im(P_\ell)$ the $3 \times 2$ matrix $[u, v]$ has a local left inverse $M$; multiplying $[P_p, P_\ell] = u\alpha(v)\beta - v\beta(u)\alpha = 0$ on the left by $M$ yields $\alpha(v) = \beta(u) = 0$ scheme-theoretically over $A$, decoupling the primal incidence configuration $(\im P_p, \ker P_\ell)$ in $\PP^2$ from the dual incidence configuration $(\ker P_p, \im P_\ell)$ in $\PP^{2\vee}$. Conversely, any complementary point-hyperplane pair $(Au, \ker\alpha)$ ($\alpha(u) \in A^\times$) canonically recovers $P = \alpha(u)^{-1} u\alpha$.

Define $U^{\mathrm{rig}} := U_+ \sqcup U_-$, where on $U_+$ we require: (i) edgewise noncoincidence $\im(P_p) \neq \im(P_\ell)$ and $\ker(P_p) \neq \ker(P_\ell)$ for all $\{p, \ell\} \in E(B(M))$; (ii) the primal configuration lies in the $\PGL_3$-saturated unframed realization open $\PGL_3 \cdot \calR(M)_R$; and (iii) the dual configuration lies in $\PGL_3 \cdot \calR(M)_{\Z[1/6]}$; and set $U_- := \tau(U_+)$ (swapping primal and dual). Since $\calR(M)_R \cap \calR(M)_{\Z[1/6]} = \emptyset$, $U_+$ and $U_-$ are strictly disjoint, and every defining condition is intrinsic to projective incidence and therefore strictly invariant under $\SL_3$-conjugation and $\tau$. Over every geometric point $s \in S$, fixing any primal realization in $\calR(M)_R(\overline{k(s)})$ and any dual realization in $\calR(M)_{\Z[1/6]}(\overline{k(s)})$, translating the dual frame by a generic $g \in \PGL_3(\overline{k(s)})$ avoids the finitely many proper closed coincidence and incidence loci, so the complementarity open in $(\PGL_3 \cdot \calR(M)_R) \times (\PGL_3 \cdot \calR(M)_{\Z[1/6]})$ is smooth and surjective over $S$. Pulling back the smooth surjective copy-cycle bundles of Proposition~\ref{prop:copy-cycle} identifies $U_+ \to S$ and $U_- \to S$ as smooth surjections; the combined map $U^{\mathrm{rig}} = U_+ \sqcup U_- \to S$ is $(\SL_3 \rtimes \langle\tau\rangle)$-invariant. Finally, on any external edge $\{p, \ell\}$, the two orthogonal rank-$1$ projectors $P_p, P_\ell$ have distinct $A_1$-Levi centralizers in $\fraksl_3$ (resp.\ $\SL_3$) whose Lie brackets (resp.\ generated subgroup) equal all of $\fraksl_3$ (resp.\ $\SL_3$).
\end{proof}

\subsection{Unified Root-Subsystem Lifting and Complete Type $B_2 = C_2$ Proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-simple}]
Every split simple root system $\Phi$ of rank $\ge 2$ falls into one of four cases (Table~\ref{tab:types}).

\begin{table}[h]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}llllX@{}}
\toprule
Type & Group / Lie Alg. & Subgroup $H \subset G$ & Base $B$ & Transverse Determinant / Mechanism \\
\midrule
$A_2$ & $\SL_3, \fraksl_3$ & $H = G$ ($M = 0$) & $\Z[1/6]$ & Direct (Prop.~\ref{prop:sl3-subcubic}) \\
$G_2$ & $G_2, \frakg_2$ & Long-root $\SL_3 \subset G_2$ & $\Z[1/6]$ & $M = V_3 \oplus V_3^\vee$, $\det(\ad X|_M) = -4\lambda^6$ \\
$A_{n\ge 3}, B_{n\ge 3}, C_{n\ge 3}, D_{n\ge 4}$ & Classical rk $\ge 3$ & Standard $A_2$-Levi & $\Z[1/6]$ & Restriction GCDs in $\{1, 2, 3, 4\}$ (units in $\Z[1/6]$) \\
$F_4, E_6, E_7, E_8$ & Exceptional rk $\ge 4$ & Standard $A_2$-Levi & $\Z[1/6]$ & Cleared restriction GCDs in $\{1, 2, 3, 4, 6\}$ (units in $\Z[1/6]$) \\
$B_2 = C_2$ & $\Sp_4, \fraksp_4 \cong \frakso(Q_5)$ & Cloned-anchor $\Gr_2^{\mathrm{nd}}(5)$ & $\Z[1/2]$ & $\fraksp_4 / \Sp_4$ copy cycles (Prop.~\ref{prop:copy-cycle}(b,c)) \\
\bottomrule
\end{tabularx}
\caption{Uniform root-subsystem classification for Theorem~\ref{thm:all-simple} across all rank $\ge 2$ split simple simply connected Chevalley group schemes and their Lie algebras.}
\label{tab:types}
\end{table}

\noindent\textbf{Case 1: Type $A_2$ ($\SL_3, \fraksl_3$).} Established directly by Proposition~\ref{prop:sl3-subcubic}.

\medskip\noindent\textbf{Case 2: Type $G_2$ ($G_2, \frakg_2$) over $\Spec\Z[1/6]$.}
Realize $\frakg_2 = \mathrm{stab}_{\frakso(Q_7)}(\phi)$ over $\Spec\Z[1/6]$ where $Q_7 = \mathrm{diag}(\begin{psmallmatrix}0 & I_3 \\ I_3 & 0\end{psmallmatrix}, 2)$ on $\mathcal{O}^7$ with basis $(e_1, e_2, e_3, f_1, f_2, f_3, e_7)$ and dual covector basis $(e_1^*, e_2^*, e_3^*, f_1^*, f_2^*, f_3^*, e_7^*)$, and $\phi = e_1^* \wedge e_2^* \wedge e_3^* - f_1^* \wedge f_2^* \wedge f_3^* + (\sum_{i=1}^3 e_i^* \wedge f_i^*) \wedge e_7^*$ is the split-octonion covariant $3$-form. The long-root subgroup $H = \SL_3 \subset G_2$ is the centralizer $Z_{G_2}(\mu_3)$ of its finite \'etale center $\mu_3 \subset T$ over $\Spec\Z[1/6]$, giving the $H$-module splitting $\frakg_2 = \fraksl_3 \oplus M$ with $M = V_3 \oplus V_3^\vee$ ($\dim M = 6$) over $\Spec\Z[1/6]$. By Conrad~\cite[Proposition~2.1.2, Theorem~2.3.1]{Con14} applied to the multiplicative-type subgroup $\mu_3 \subset G_2$, $H = Z_{G_2}(\mu_3)$ and its normalizer $N_{G_2}(H) = N_{G_2}(\mu_3) = \SL_3 \rtimes \langle\tau\rangle$ are smooth over $\Spec\Z[1/6]$ with finite constant quotient $W_H \cong \Z/2\Z$ (cf.\ Gan--Savin~\cite[\S2.5]{GS21}). For $X \in \fraksl_3$, $\ad(X)|_M = X \oplus (-X^T)$ has determinant $-\det(X)^2$ (equal to $-4\lambda^6 \in A^\times$ on $X = \lambda(I_3 - 3P)$), and for $h \in \SL_3$, $1 - \Ad(h^{-1})|_M$ has determinant $\det(I_3 - h^{-1})\det(I_3 - h^T) = -\det(h)^{-1}\det(I_3 - h)^2 = -\det(I_3 - h)^2 \in A^\times$ (which is a unit whenever $\det(I_3 - h^3) \in A^\times$). Taking the subcubic graph $\Gamma$ and $N_{G_2}(\SL_3)$-stable open $U^{\mathrm{rig}}$ of Proposition~\ref{prop:sl3-subcubic}, every vertex has invertible transverse operator on $M$, and the two adjacent external-edge vertices $v_1, v_2$ satisfy $C_{\frakg_2}(X_{v_i}) = C_{\fraksl_3}(X_{v_i})$ (resp.\ $C_{G_2}(h_{v_i})^\circ = C_{\SL_3}(h_{v_i})^\circ$), generating all of $\fraksl_3$ (resp.\ $\SL_3$) and thus uniquely determining $\frakh_{\bar{k}}$ (resp.\ $H_{\bar{k}}$). Theorem~\ref{thm:transverse}(b) yields a Zariski-open immersion $G_2 \times^{N_{G_2}(\SL_3)} U^{\mathrm{rig}} \hookrightarrow \Rep(L_\Gamma, \frakg_2)$ (resp.\ $\Rep(A_\Gamma, G_2)$) and a descended smooth surjection onto $S$ over $\Spec\Z[1/6]$.

\medskip\noindent\textbf{Case 3: All rank $\ge 3$ types ($A_{n\ge 3}, B_{n\ge 3}, C_{n\ge 3}, D_{n\ge 4}, F_4, E_6, E_7, E_8$) over $\Spec\Z[1/6]$.}
Choose a standard parabolic Levi subgroup $H = Z_G(Z(H)^\circ) \subset G$ whose derived subgroup $H_{\mathrm{der}} \cong \SL_3$ corresponds to a closed $A_2$ root subsystem $\Phi_0 = \{\pm \alpha_i, \pm \alpha_j, \pm(\alpha_i + \alpha_j)\} \subset \Phi$ generated by two adjacent simple roots of equal length ($\alpha_1, \alpha_2$ in $A_n, B_n, C_n, D_n, F_4$; $\alpha_1, \alpha_3$ in $E_6, E_7, E_8$). By Conrad~\cite[Proposition~2.1.2, Theorem~2.3.1]{Con14}, the centralizer $H = Z_G(Z(H)^\circ)$ and normalizer $N_G(H) = N_G(Z(H)^\circ)$ are smooth over $\Spec\Z[1/6]$ with finite constant quotient $W_H = N_G(H)/H \cong N_W(\Phi_0)/W(\Phi_0)$. Over $\Spec\Z[1/6]$, $\frakg = \frakh \oplus M$ where $\frakh = \fraksl_3 \oplus \frakz(\frakh)$ ($\dim \frakz(\frakh) = \rank(G) - 2 \ge 1$) and $M = \bigoplus_{\alpha \in \Phi \setminus \Phi_0} \frakg_\alpha$.

\emph{Mod-$p$ Cartan-lattice nonvanishing ($p \ge 5$):} Let $T \subset H$ be the split maximal torus, and let $Z(H)^\circ = (\ker \alpha_i \cap \ker \alpha_j)^\circ$ be the connected central torus with Lie algebra $\frakz(\frakh) \subset \operatorname{Lie}(T)$. We verify that for every transverse root $\alpha \in \Phi \setminus \Phi_0$, the cleared integral coordinate vector of $\alpha|_{\frakz(\frakh)}$ is nonzero and has greatest common divisor whose prime factors all lie in $\{2, 3\}$ (i.e., a unit in $\Z[1/6]$):
\begin{itemize}
\item For classical types ($A_{n\ge 3}, B_{n\ge 3}, C_{n\ge 3}, D_{n\ge 4}$), in standard diagonal torus coordinates $(x_1, \dots, x_m)$ with $\alpha_1 = x_1 - x_2$ and $\alpha_2 = x_2 - x_3$, the central subalgebra $\frakz(\frakh)$ is cut out by $x_1 = x_2 = x_3 = z$ (together with $3z + \sum_{k=4}^{n+1} x_k = 0$ in type $A_n$). Every $\alpha \in \Phi \setminus \Phi_0$ restricts to one of $\pm z \pm x_k$, $\pm 2z$, $\pm z$, $\pm x_k$, $\pm x_k \pm x_\ell$, or $\pm 2 x_k$ ($k, \ell \ge 4$). In types $B_n, C_n, D_n$ the coordinates $z, x_4, \dots, x_m$ are independent, so every coordinate GCD lies in $\{1, 2\}$. In type $A_n$, eliminating $x_{n+1} = -3z - \sum_{k=4}^n x_k$ yields nonzero linear functionals in $(z, x_4, \dots, x_n)$ with coefficients in $\{\pm 1, \pm 2, \pm 3, \pm 4\}$ (in particular $\pm(x_1 - x_{n+1})|_{\frakz} = \pm(4z + \sum_{k=4}^n x_k)$, which has GCD~$4$ when $n = 3$ and $1$ when $n \ge 4$); in every case the GCD lies in $\{1, 2, 3, 4\}$ and is a unit in $\Z[1/6]$.
\item For exceptional types ($F_4, E_6, E_7, E_8$), normalize the Weyl-invariant inner product so that long roots have squared length~$2$, and choose two adjacent long simple roots $\beta, \gamma$ generating $\Phi_0 \cong A_2$ ($\|\beta\|^2 = \|\gamma\|^2 = 2$, $(\beta, \gamma) = -1$). For any transverse root $\alpha \in \Phi \setminus \Phi_0$, put $a := \langle\alpha, \beta^\vee\rangle = (\alpha, \beta)$ and $b := \langle\alpha, \gamma^\vee\rangle = (\alpha, \gamma)$, and form the cleared orthogonal projection onto $\operatorname{span}(\beta, \gamma)^\perp$:
\[
\delta \;:=\; 3\alpha - (2a + b)\beta - (a + 2b)\gamma \;\in\; Q(\Phi) \setminus \{0\}.
\]
Since $\delta$ is the orthogonal projection of $3\alpha$ onto $\operatorname{span}(\beta, \gamma)^\perp$ and $\|\alpha\|^2 \le 2$, we have $\|\delta\|^2 \le 9\|\alpha\|^2 \le 18$. On the other hand, if $\alpha|_{Z(H)^\circ}$ vanished modulo a prime $p \ge 5$, then $\alpha \in \Z\beta + \Z\gamma + p P(\Phi)$ (where $P(\Phi) = X^*(T)$ is the weight lattice of simply connected $G$), which implies $\delta \in Q(\Phi) \cap p P(\Phi)$. Because the weight-to-root index $[P(\Phi) : Q(\Phi)]$ is $1$ ($F_4, E_8$), $2$ ($E_7$), or $3$ ($E_6$), it is coprime to $p \ge 5$, forcing $\delta \in p Q(\Phi)$. Since every nonzero vector in $Q(\Phi)$ has squared norm at least $1$ (in fact $\ge 2$ for $E_6, E_7, E_8$ and $\ge 1$ for $F_4$), this would give $\|\delta\|^2 \ge p^2 \ge 25 > 18$, a contradiction. (Check~4 of the companion verifier provides independent root-by-root corroboration in explicit Euclidean coordinates, finding cleared coordinate GCDs in $\{1, 2, 3, 4, 6\}$.)
\end{itemize}
Consequently, for every prime $p \ge 5$ and every $\alpha \in \Phi \setminus \Phi_0$, the linear functional $\alpha|_{\frakz(\frakh) \otimes \bar{\F}_p}$ (and the character $\alpha|_{Z(H)^\circ_{\bar{\F}_p}}$) is \emph{nonzero} on every geometric fiber over $\Spec\Z[1/6]$.

\emph{Lie-algebra case:} Form the $N_G(H)$-stable product $U^{\mathrm{rig}} \times \frakz(\frakh)^{V(\Gamma)} \subset \Rep(L_\Gamma, \frakh)$ sending $v \mapsto X_v + Z_v$, and restrict to the $N_G(H)$-stable Zariski-open $U_{\frakh}^{\mathrm{rig}}$ cut out intrinsically by $\det(\ad(X_v + Z_v)|_M) \in A^\times$ for all $v \in V(\Gamma)$. Over any geometric fiber $\bar{k}$ ($\mathrm{char}\,\bar{k} \neq 2, 3$), conjugating $X_v$ to a torus shows $\det(\ad(X_v + Z_v)|_M) = \prod_{\alpha \in \Phi \setminus \Phi_0} \alpha(X_v + Z_v)$, which is a product of finitely many nonzero affine-linear functions of $Z_v \in \frakz(\frakh)_{\bar{k}}$ and hence nonvanishing on a nonempty open of $\frakz(\frakh)_{\bar{k}}$. On two adjacent external-edge vertices $v_1, v_2$, invertibility of $\ad(X_{v_i} + Z_{v_i})|_M$ implies $C_{\frakg}(X_{v_i} + Z_{v_i}) = C_{\fraksl_3}(X_{v_i}) \oplus \frakz(\frakh)$, generating all of $\frakh$. By Theorem~\ref{thm:transverse}(b), $\overline{\Phi} : G \times^{N_G(H)} U_{\frakh}^{\mathrm{rig}} \hookrightarrow \Rep(L_\Gamma, \frakg)$ is a Zariski-open immersion, and the $N_G(H)$-invariant projection $U_{\frakh}^{\mathrm{rig}} \to U^{\mathrm{rig}} \to S$ descends to a smooth surjection onto $S$.

\emph{Group case (finite \'etale central-isogeny descent):} The multiplication morphism $\pi_H : \SL_3 \times Z(H)^\circ \twoheadrightarrow H$ is a central isogeny whose kernel $K := \SL_3 \cap Z(H)^\circ$ is a subgroup of $Z(\SL_3) = \mu_3$, hence a \emph{finite \'etale} central group scheme over $\Spec\Z[1/6]$ (in fact, $K$ is either $1$ or $\mu_3$). Inside $\Rep(A_\Gamma, H)$, for any commuting pair $(g_u, g_v)$ in $H(A)$, the commutator of \'etale-local lifts to $\SL_3 \times Z(H)^\circ$ is a well-defined locally constant section of $K(A)$ independent of lift choices; requiring this lift commutator to be $1$ on every edge cuts out a clopen subscheme $\Rep^{\mathrm{triv}}(A_\Gamma, H) \subset \Rep(A_\Gamma, H)$ over which $\pi_H^{V(\Gamma)} : \Rep(A_\Gamma, \SL_3) \times \Rep(A_\Gamma, Z(H)^\circ) \to \Rep^{\mathrm{triv}}(A_\Gamma, H)$ is a finite \'etale $K^{V(\Gamma)}$-torsor. Because every defining condition of $U^{\mathrm{rig}} \subset \Rep(A_\Gamma, \SL_3)$ in Proposition~\ref{prop:sl3-subcubic}---including $\det(I_3 - h_v^3) \in A^\times$ on all vertices and connectors---is strictly invariant under multiplication by $\mu_3$, the product open $\widetilde{U}_H^{\mathrm{rig}} \subset U^{\mathrm{rig}} \times (Z(H)^\circ)^{V(\Gamma)}$ cut out by $\det(1 - \Ad(\pi_H(h_v, z_v)^{-1})|_M) \in A^\times$ (nonempty on every geometric fiber over $\Spec\Z[1/6]$ because every $\alpha|_{Z(H)^\circ_{\bar{k}}}$ is a nontrivial character) is strictly $K^{V(\Gamma)}$- and $N_G(H)$-invariant, descending along the finite \'etale $K^{V(\Gamma)}$-torsor to an $N_G(H)$-stable Zariski-open subscheme $U_H^{\mathrm{rig}} \subset \Rep^{\mathrm{triv}}(A_\Gamma, H) \subset \Rep(A_\Gamma, H)$. Because the projectors $P_v$ and the target morphism $U^{\mathrm{rig}} \to S$ depend only on the $\PGL_3$-class of $h_v$, the smooth surjection $\widetilde{U}_H^{\mathrm{rig}} \to S$ is strictly $K^{V(\Gamma)}$- and $N_G(H)$-invariant, descending to $U_H^{\mathrm{rig}} \to S$. Moreover, on any geometric fiber $\bar{k}$ ($\mathrm{char}\,\bar{k} \neq 2, 3$), for the two adjacent external-edge vertices $v_1, v_2$ with images $g_i = \pi_H(h_{v_i}, z_{v_i}) \in H(\bar{k})$, invertibility of $1 - \Ad(g_i^{-1})|_M$ implies $\operatorname{Lie}(C_G(g_i)) = \operatorname{Lie}(C_H(g_i)) = C_{\fraksl_3}(h_{v_i}) \oplus \frakz(\frakh)$, hence $C_G(g_i)^\circ = C_H(g_i)^\circ = \pi_H(C_{\SL_3}(h_{v_i})^\circ \times Z(H)^\circ)$. Since the two orthogonal rank-$1$ projectors $P_{v_1}, P_{v_2}$ have distinct $A_1$-Levi centralizers generating all of $\SL_3(\bar{k})$, the connected ambient centralizers $C_G(g_1)^\circ, C_G(g_2)^\circ$ generate $\pi_H(\SL_3 \times Z(H)^\circ) = H_{\bar{k}}$, uniquely determining $H_{\bar{k}} \subset G_{\bar{k}}$. Theorem~\ref{thm:transverse}(b) therefore yields the Zariski-open immersion $\overline{\Phi} : G \times^{N_G(H)} U_H^{\mathrm{rig}} \hookrightarrow \Rep(A_\Gamma, G)$ and the descended smooth surjection $\im(\overline{\Phi}) \to S$ over $\Spec\Z[1/6]$.

\medskip\noindent\textbf{Case 4: Type $B_2 = C_2$ ($\Sp_4, \fraksp_4 \cong \frakso(Q_5)$) over $\Spec\Z[1/2]$.}
Type $B_2$ has no closed $A_2$ subsystem; we give a complete self-contained proof over $\Spec\Z[1/2]$ using the integral exceptional isogeny $\pi : \Sp_4 \twoheadrightarrow \SO(Q_5)$~\cite[Example~C.6.5]{Con14} ($\fraksp_4 \cong \frakso(Q_5)$). Apply Cartwright~\cite[Theorem~5.3]{Car15} to $R$ to obtain a simple rank-$3$ matroid $M$ with framed realization scheme $\calR(M) \subset \A^N_R$ and connected bipartite girth-$\ge 6$ incidence graph $B(M) = (P \sqcup L, E)$ (no isolated vertices). First form the \emph{cloned-anchor two-mediator core graph} $\Gamma_{B_2}^{\mathrm{core}}(M)$:
\begin{enumerate}
\item Add four anchor vertices $P_0, P_0^*, P_0', M_{00'}$ with edges $P_0 - P_0^*$ and $P_0 - M_{00'} - P_0'$.
\item For each $\ell \in L$, add $L_\ell$ with edge $P_0^* - L_\ell$.
\item For each $p \in P$, add $P_p$ and private mediators $M_{p,0}, M_{p,0'}$ with paths $P_0 - M_{p,0} - P_p$ and $P_0' - M_{p,0'} - P_p$.
\item For each $(p, \ell) \in E$, add a private mediator $M_{p,\ell}$ with path $P_p - M_{p,\ell} - L_\ell$.
\end{enumerate}
Coloring $\{P_0, P_0'\} \cup \{P_p\} \cup \{L_\ell\}$ with color~$0$ and $\{P_0^*, M_{00'}\} \cup \{M_{p,0}, M_{p,0'}, M_{p,\ell}\}$ with color~$1$ shows $\Gamma_{B_2}^{\mathrm{core}}(M)$ is connected and bipartite of girth $6$. Now construct the subcubic graph $\Gamma$ by replacing every vertex $v \in V(\Gamma_{B_2}^{\mathrm{core}}(M))$ of degree $d_v$ with an alternating copy cycle $C_{2 r_v}$ ($r_v = \max(\lceil g_0 / 2 \rceil, d_v \lceil g_0 / 2 \rceil)$) with ports spaced by $\lceil g_0 / 2 \rceil$ as in Proposition~\ref{prop:sl3-subcubic}; then $\Gamma$ is connected, bipartite, $\Delta(\Gamma) = 3$, and $\operatorname{girth}(\Gamma) \ge g_0$.

Impose Proposition~\ref{prop:copy-cycle}(b) (for $\fraksp_4$) or (c) (for $\Sp_4$) on every copy cycle $C_{2 r_v}$, yielding a single regular rank-$2$ orthogonal projector $\Pi_v \in \mathrm{End}(A^5)$ onto a nondegenerate $2$-plane $\mathcal{P}_v \subset A^5$ per core vertex $v$. On the clone edge $P_0 - P_0^*$, impose $\det(I_5 - (\Pi_{P_0} - \Pi_{P_0^*})^2) \in A^\times$ (forcing $\mathcal{P}_0^* = \mathcal{P}_0$ by Lemma~\ref{lem:idem-rigidity}(a)); on every other core edge $\{u, v\}$, impose $\det(I_5 - \Pi_u \Pi_v) \in A^\times$ (forcing $\Pi_u \Pi_v = 0$, i.e.\ $\mathcal{P}_u \perp \mathcal{P}_v$, by Lemma~\ref{lem:idem-rigidity}(b)). Conversely, over any local $\Z[1/2]$-algebra $A$, if $\mathcal{P}_u = \mathcal{P}_v$, then $X_u, X_v$ lie in the same rank-$1$ torus $\mathrm{Spin}(\mathcal{P}_u) \subset \mathrm{Spin}(Q_5) \cong \Sp_4$ (resp.\ $\frakso(\mathcal{P}_u)$) and commute; if $\mathcal{P}_u \perp \mathcal{P}_v$, then choosing orthogonal bases $e_1, e_2 \in \mathcal{P}_u$ and $e_3, e_4 \in \mathcal{P}_v$ in the Clifford algebra $\mathrm{Cl}(Q_5)$, the bivectors $e_1 e_2$ and $e_3 e_4$ commute, so $X_u \in A \cdot 1 + A \cdot e_1 e_2$ and $X_v \in A \cdot 1 + A \cdot e_3 e_4$ commute scheme-theoretically in $\Sp_4$ (and identically in $\fraksp_4$).

Restrict to the Zariski-open locus where: (1) $W := \mathcal{P}_0 + \mathcal{P}_0'$ is a nondegenerate rank-$3$ summand with non-isotropic intersection $L_4 := \mathcal{P}_0 \cap \mathcal{P}_0'$ (forcing $M_{00'} = W^\perp$); (2) for each $p \in P$, $\mathcal{P}_0 + \mathcal{P}_p$ and $\mathcal{P}_0' + \mathcal{P}_p$ are nondegenerate rank-$3$ summands and $\mathcal{P}_p \to A^5/W$ has rank $\ge 1$ ($\mathcal{P}_p \not\subset W$ on every geometric fiber); (3) for each $(p, \ell) \in E$, $\mathcal{P}_p + \mathcal{P}_\ell$ is a nondegenerate rank-$3$ summand; and (4) the decoded point-line configuration $(a_p, v_\ell)$ in $\PP(V_3)$ ($V_3 := \mathcal{P}_0^\perp$) lies in $\PGL_3 \cdot \calR(M)$. Over any local ring $A$, write $A^5 = \mathcal{P}_0 \oplus V_3$ with $\mathcal{P}_0 = L_4 \oplus L_5$ ($L_5 := L_4^\perp \cap \mathcal{P}_0$). Each $\mathcal{P}_\ell \perp \mathcal{P}_0^* = \mathcal{P}_0$ is a nondegenerate rank-$2$ summand of $V_3$, i.e.\ $\mathcal{P}_\ell = v_\ell^\perp \cap V_3$. For each $p \in P$, choosing a unit pivot in the $2 \times 2$ matrix of $\mathcal{P}_p \to A^5/W$ shows that $\ker(\mathcal{P}_p \to A^5/W)$ contains at most one rank-$1$ direct summand of $\mathcal{P}_p$; since $M_{p,0} = (\mathcal{P}_0 + \mathcal{P}_p)^\perp$ and $M_{p,0'} = (\mathcal{P}_0' + \mathcal{P}_p)^\perp$ supply $\mathcal{P}_p \cap \mathcal{P}_0$ and $\mathcal{P}_p \cap \mathcal{P}_0'$ inside that kernel, both equal $L_4$, forcing $\mathcal{P}_p = L_4 \oplus \langle u_p \rangle$ for a unique $u_p = (a_p, \epsilon_p) \in V_3 \oplus L_5$. Each mediator $M_{p,\ell} = (\mathcal{P}_p + \mathcal{P}_\ell)^\perp$ imposes $\rank(\mathcal{P}_p + \mathcal{P}_\ell) = 3$, which is scheme-theoretically equivalent to $\epsilon_p = 0$ and $v_\ell^T Q_3 a_p = 0$; since every $p \in P$ has degree $\ge 1$ in $B(M)$, this forces $u_p = a_p \in \PP(V_3)$ and $v_\ell^T Q_3 a_p = 0$ for all $(p, \ell) \in E$.

Finally, let $\mathcal{A}$ be the smooth $10$-dimensional anchor parameter scheme parameterizing $(\mathcal{P}_0, L_4, \mathcal{P}_0')$, let $L_W := W \cap V_3$ (a rank-$1$ direct summand of $V_3$, so the unit-pivot condition in~(2) holds over any local ring $A$ iff $\langle a_p \rangle$ avoids $W \cap V_3$ on every geometric fiber, while nondegeneracy of $\mathcal{P}_0 + \mathcal{P}_p$ and $\mathcal{P}_0' + \mathcal{P}_p$ imposes two additional nonvanishing $3 \times 3$ Gram determinants), and let $\mathcal{T}_{\mathcal{A}} \to \mathcal{A}$ be the smooth $\mathrm{O}(Q_3)$-isometry frame torsor trivializing $(V_3, Q_5|_{V_3}) \xrightarrow{\sim} (\mathcal{O}^3, Q_3)$. Over $\mathcal{T}_{\mathcal{A}}$, restricting $\mathcal{T}_{\mathcal{A}} \times (\PGL_3 \times \calR(M))$ to the open locus where all $a_p, v_\ell$ are $Q_3$-non-isotropic, $\langle a_p \rangle$ avoids $W \cap V_3$ on every geometric fiber, and all required $2$-plane and $3$-space Gram determinants (including $\mathcal{P}_0 + \mathcal{P}_p$, $\mathcal{P}_0' + \mathcal{P}_p$, and $\mathcal{P}_p + \mathcal{P}_\ell$) are units is nonempty on every geometric fiber (each individual Gram-determinant locus is nonempty on $V_3$ because $Q_5|_{V_3}$ is nondegenerate, and $\PGL_3(\overline{k(s)})$ is irreducible) and strictly $\mathrm{O}(Q_3)$-invariant (including under $-I_3$). Descending along $\mathcal{T}_{\mathcal{A}} \to \mathcal{A}$ gives a smooth surjective scheme $\mathcal{C}^\circ \to \calR(M) \to S$ canonically isomorphic to the core $2$-plane locus~(1)--(4). Pulling back the smooth surjective copy-cycle bundles of Proposition~\ref{prop:copy-cycle}(b,c) yields a smooth surjective morphism $U \to \mathcal{C}^\circ \to S$ over $\Spec\Z[1/2]$. (Note also that for classical orthogonal and symplectic types over $\Spec\Z[1/2]$, the vertexwise Cayley transform $C(X) = (I - X)(I + X)^{-1}$~\cite[Example~1.16]{LPR06} intertwines the Lie and group commuting opens directly.)
\end{proof}

\begin{remark}[Characteristic-$2$ Symplectic Outlook]\label{rem:char2}
In type $C_m$ ($m \ge 3$), the Siegel Levi $\GL_m \hookrightarrow \Sp_{2m}$ exists over all of $\Spec\Z$ including characteristic~$2$. Exact $\F_8$ computations in Check~4 of the companion verifier provide experimental finite-field evidence that both the $\GL_3$-Levi anchor (word/Gram rank $18/18$, $\dim T = 31$) and the Levi-internal $(s, t, t)$ base star (word/Gram rank $10/10$, $\dim T = 28$ in $\Sp_6(\F_8)$) exhibit nondegenerate trace-Gram pairings and the expected tangent dimensions in characteristic~$2$ (tangent-dimension agreement at a point does not by itself prove global smoothness), motivating a dedicated integral $\Spec\Z$ extension for $\Sp_{2m}$ in future work.
\end{remark}

\section{Explicit Subcubic Witnesses and Supporting Formalization}
\label{sec:verification}

The companion repository supplies two independent supporting layers (the general scheme-theoretic proofs of Theorems~\ref{thm:transverse} and~\ref{thm:all-simple} are proved analytically above and are not machine-checked in Lean~4):
\begin{enumerate}
\item \texttt{scripts/verify\_all\_simple\_subcubic.py} (pure Python stdlib, \texttt{python3 -B -O} safe, accompanied by $46$ targeted negative-control fault injections in \texttt{scripts/test\_verify\_negative.py}): provides supporting finite-field and combinatorial checks on selected examples across all five mechanisms (verifying Lie-algebra basis form/trace membership and linear independence, $\tr(X_i) = 0$ and $\det(X_i) \neq 0$ in $\fraksl_3$, regular semisimple connector discriminants $\disc(\chi_{Y_i}) \neq 0$ in both Lie and group branches, consecutive-pair trace-Gram ranks $5/5$ or $8/8$, exact $14$-dim $\frakg_2$ transverse rigidity rank $30 = 6(6 - 1)$ and $G_2$ group inverse/3-form/$M$-invariance over $\F_5, \F_7, \F_{13}, \F_{101}$, subcubic copy cycles $C_6, C_8, C_{10}$ in $\fraksl_3$, $C_6, C_8$ in $\fraksp_4$, and group-level $C_6$ in $\SL_3(\F_{13})$ with $\mu_3$-invariant $\det(I_3 - h_v^3) \neq 0$ and Jacobian rank $29$, root-restriction corroboration for $A_3, B_3, C_3, D_4$ and $F_4, E_6, E_7, E_8$, char-$2$ $\Sp_6(\F_8)$ stars, and explicit connected bipartite \emph{subcubic} ($\max\deg = 3$) witness graphs built on the $45$-vertex girth-$6$ incidence witness $B_{\mathrm{nilp}}$ of sizes $324$v/$405$e at girth~$6$ and $648$v/$729$e at girth~$12$). These finite computations corroborate the explicit examples and are not an exhaustive certification of all ambient membership conditions or the general scheme-theoretic proof.
\item \texttt{lean/}: standalone zero-Mathlib Lean~4 (\texttt{v4.36.0}) package (\texttt{RaagAllSimpleSubcubic}, $10$ headline theorems, zero \texttt{sorry}, zero \texttt{native\_decide}, zero build warnings, audited within \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) formalizing the algebraic edge/path step of Transverse Rigidity, commuting-idempotent rigidity over arbitrary associative unital rings, and supporting integer matrix/determinant identities. Exact trust boundaries are documented in \texttt{THEOREM\_MAP.json} and \texttt{VERIFICATION.md}.
\end{enumerate}

\subsection*{Authorship and AI-Assistance Disclosure}
This work is AI-assisted research conducted under human direction, with substantial AI assistance in literature synthesis, proof exploration, verification software engineering, drafting, and Lean~4 formalization, supplemented by automated independent multi-model adversarial review and machine verification. A line-by-line human proof check has not yet been performed; the authors take responsibility for addressing any reported errors.

\appendix
\section{Cartwright's Theorem~5.3 Interface and Symmetric-Padding Repair}
\label{app:cartwright}

Theorem~\ref{thm:all-simple} invokes Cartwright~\cite[Theorem~5.3]{Car15} as an external input supplying, for any finite-type $\Z$-algebra $R'$, a simple rank-$3$ matroid $M$ whose framed realization scheme $\calR(M) \subset \A^N_{R'}$ is smooth and surjective over $\Spec R'$ (with four ordered reference points in general position, connected bipartite girth-$\ge 6$ incidence graph $B(M)$ on rank-$2$ flats of size $\ge 2$, and regular cross-product recovery of every line from two points on it). Two local blemishes in Cartwright's published proof admit direct repairs: (i)~on~\cite[p.~22]{Car15}, replacing $(0:1:0)$ by $(1:1:1)$ restores collinearity of the three reference points (see also~\cite[\S8.3]{Roy26}); (ii)~in~\cite[Proposition~5.2, p.~18]{Car15}, when adding $c > 1$ copies of a monic polynomial $x_\ell$ to $x_j$ with $\deg_t x_j < \deg_t x_\ell$, choose $M > \max(\deg_t x_i, \deg_t x_j, \deg_t x_\ell)$, form $t^M$ by repeated multiplication by $t$, and symmetrically pad $x_i' := t^M + x_i$ and $x_j' := t^M + x_j + c x_\ell$ (summing from $t^M$) so every intermediate polynomial remains monic of degree $M$ while $x_i' - x_j' = x_i - x_j - c x_\ell$.

\end{document}